\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm,url}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\author{Xiao Yichen\\[3pt]\small Independent Researcher\\\small ORCID 0009-0004-8474-7298}
\date{}
\ifdefined\pdfglyphtounicode
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenrightBig}{0029}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{bracketleftbig}{005B}
\pdfglyphtounicode{bracketleftBig}{005B}
\pdfglyphtounicode{bracketleftbigg}{005B}
\pdfglyphtounicode{bracketleftBigg}{005B}
\pdfglyphtounicode{bracketrightbig}{005D}
\pdfglyphtounicode{bracketrightBig}{005D}
\pdfglyphtounicode{bracketrightbigg}{005D}
\pdfglyphtounicode{bracketrightBigg}{005D}
\pdfglyphtounicode{floorleftbig}{230A}
\pdfglyphtounicode{floorleftBig}{230A}
\pdfglyphtounicode{floorleftbigg}{230A}
\pdfglyphtounicode{floorleftBigg}{230A}
\pdfglyphtounicode{floorrightbig}{230B}
\pdfglyphtounicode{floorrightBig}{230B}
\pdfglyphtounicode{floorrightbigg}{230B}
\pdfglyphtounicode{floorrightBigg}{230B}
\pdfglyphtounicode{ceilingleftbig}{2308}
\pdfglyphtounicode{ceilingleftBig}{2308}
\pdfglyphtounicode{ceilingleftbigg}{2308}
\pdfglyphtounicode{ceilingleftBigg}{2308}
\pdfglyphtounicode{ceilingrightbig}{2309}
\pdfglyphtounicode{ceilingrightBig}{2309}
\pdfglyphtounicode{ceilingrightbigg}{2309}
\pdfglyphtounicode{ceilingrightBigg}{2309}
\pdfglyphtounicode{braceleftbig}{007B}
\pdfglyphtounicode{braceleftBig}{007B}
\pdfglyphtounicode{braceleftbigg}{007B}
\pdfglyphtounicode{braceleftBigg}{007B}
\pdfglyphtounicode{bracerightbig}{007D}
\pdfglyphtounicode{bracerightBig}{007D}
\pdfglyphtounicode{bracerightbigg}{007D}
\pdfglyphtounicode{bracerightBigg}{007D}
\pdfglyphtounicode{angbracketleftbig}{27E8}
\pdfglyphtounicode{angbracketleftBig}{27E8}
\pdfglyphtounicode{angbracketleftbigg}{27E8}
\pdfglyphtounicode{angbracketleftBigg}{27E8}
\pdfglyphtounicode{angbracketrightbig}{27E9}
\pdfglyphtounicode{angbracketrightBig}{27E9}
\pdfglyphtounicode{angbracketrightbigg}{27E9}
\pdfglyphtounicode{angbracketrightBigg}{27E9}
\fi
\title{A weighted bound and sharp gaps for Latin subsquares near half the order}
\begin{document}
\maketitle
\begin{abstract}
We weight each subsquare of order $m$ in a Latin square of order $n$ by its defect $n-2m$. For a family of distinct subsquares with weights in $[1,s]$, we prove that the total weight is at most $n$ if $n\ge16s^2$. When $n\ge720s^2$, equality forces a partition into equal blocks indexed by the nonzero vectors of a binary vector space. We study when a family close to equality extends to an extremal family in the same square. We describe the exceptional case and determine sharp shortfalls along infinite sequences of orders.\par\smallskip\noindent\textit{Keywords.} Latin square, subsquare, binary vector space, extremal combinatorics.
\end{abstract}
\section{A joint count for different orders}
A Latin square of order $n$ can be viewed as a set of triples on three disjoint sets of $n$ labels, called axes. Any two labels on different axes belong to exactly one triple, or cell. A subsquare of order $m$ selects $m$ labels on each axis. Whenever two labels in a cell are selected, so is the third. This formulation treats rows, columns and symbols alike. We count a subsquare once, regardless of the number of ways it can be marked or generated.

Let $\mathcal F$ be any family of distinct subsquares of a fixed Latin square $L$. Put
\[
   a_f=n-2m_f,\qquad M=|\mathcal F|,\qquad
   S=\sum_{f\in\mathcal F}a_f,\qquad D=n-S,
\]
where $m_f$ is the order of $f$. We call $a_f$ the defect of $f$ and $D$ the deficit of the family. All defects in $L$ have the same parity, since $a_f\equiv n\pmod 2$. We assume $1\le a_f\le s$ throughout, with $s$ a positive integer. The exclusion of zero defect is essential for the arguments.

\begin{theorem}\label{bound}
If $n\ge 16s^2$ then $S\le n$.
\end{theorem}

In particular, the number of subsquares of any one order $(n-a)/2$ with $1\le a\le s$ is at most $\lfloor n/a\rfloor$. Equality in the weighted bound occurs for infinitely many orders for each $a$. To describe it, let $V$ be a vector space over $\mathbb F_2$ of order $k=2^d$ with $d\ge2$. On each axis replace every nonzero vector by a block of $a$ labels. For each row block $x$ and column block $y$ take a Latin square of order $a$ on the symbol block
\[
           x*y=\begin{cases}x+y& x\ne y,\\ x& x=y.\end{cases}
\]
We may choose the small squares independently. For fixed $x$ the products run through all nonzero vectors, so this gives a Latin square, called a binary block square here. Each nonzero linear functional on $V$ selects the blocks in its kernel on the three axes. We obtain $k-1$ distinct subsquares of order $a(k/2-1)$, each of defect $a$. Their weights sum to $n=a(k-1)$.

Say that $\mathcal F$ is \emph{completable} if $L$ already has such a block description, with $a\le s$, and every member of $\mathcal F$ is among the indicated kernel subsquares for this description. We allow independent relabelling on the three axes. Completion adds subsquares of the given square.

\begin{theorem}\label{rigid}
Suppose $n\ge 720s^2$ and $D\le M$. Then $\mathcal F$ is completable, with the following single exception up to the choices of blocks and the Latin squares within them. For some odd $a$ with $3\le a\le s$,
\[
     M=2^d,\qquad n=(a+1)(M-1)+1,\qquad D=M-1.
\]
There are $M-1$ kernel subsquares of defect $a$ in a construction with one extra label per axis, and one more subsquare of defect $1$. Section~\ref{central} gives necessary and sufficient conditions for this construction.
\end{theorem}

\begin{corollary}\label{gap}
Under the order hypothesis of Theorem~\ref{rigid}, $S=n$ holds precisely for the full kernel family of a binary block square. If $\mathcal F$ is not completable then
\[
       D\ge \begin{cases}
            (n-1)/(s+1)& s\ge3\text{ odd},\\
            (n+s)/(s+1)& s=1\text{ or }s\text{ even}.
          \end{cases}
\]
If all defects equal $a$ and the family is not completable, then $D\ge(n+a)/(a+1)$ for either parity of $a$. All these gap bounds are attained on infinite sequences of orders for each fixed parameter.
\end{corollary}

The thresholds in the two theorems are sufficient. We make no claim about their least possible values. The equality statement concerns the weighted sum. In particular, rounding a nonintegral $n/a$ down may involve a different classification.

Browning, Vojt\v{e}chovsk\'y and Wanless \cite[Theorems 2, 7 and 8]{BVW} determine the feasibility of an overlap of two prescribed orders and give bounds on the number of subsquares of a given order. We identify the numerical overlap conditions explicitly in Section~\ref{pairs}. Browning, Stones and Wanless \cite{BSW} give a general bound of the form $n^{O(\log m)}$. Browning, Cameron and Wanless \cite{BCW} consider small subsquares, including sharp orders of growth for several fixed $m$. Here $m$ grows with the ambient order, different values of $m$ can occur together, and we study the deficit of a family even when other subsquares have been left unselected.

We first prove a multiplicity bound for restriction to one subsquare and identify the classes where addition of binary words stays inside the family of possible subsquares. For Theorem~\ref{bound} we choose a sequence of restrictions that would preserve a strict counterexample. For Theorem~\ref{rigid} we must keep track of a small positive deficit as well. The key issue is whether all restrictions can be completed when the original family cannot.
\section{The two-subsquare parameters}
\label{pairs}
Encode the three selected sets of a subsquare $f$ by one binary word on the disjoint union of the axes. The old labels, which belong to the subsquare, have bit $0$. All other labels are new and have bit $1$. No cell has exactly one new label. Conversely this rule, together with the sizes of the three old sets, suffices to define a subsquare. With one old label fixed, the matching between the two remaining axes preserves their bits. On a line through a new label there are $m_f$ cells with the second label old and another $m_f$ with the third label old. The other $a_f$ cells have all labels new. Write $E_f$ for these exceptional cells over all such lines on any one axis. Then
\[
            |E_f|=a_f(n+a_f)/2 .
\]
The exceptional cells are exactly those on which the sum of the three bits is odd. Write $v_f=(-1)^f$ on an individual axis. Its coordinate sum is $-a_f$.

Take distinct subsquares $f,g$ of defects $a,b$ with $1\le a,b\le s$ and suppose $n>3s$. They have a common cell. Indeed, otherwise two axes cannot both have a common old label. Suppose the column sets are disjoint and the symbol sets are disjoint. A row old in just one subsquare, restricted to the columns of the other, must use symbols outside both. There are only $(a+b)/2$ such symbols whereas both orders exceed $s$. If the row sets coincide, use any column outside both column sets and the same argument on the common rows.

On a common old line, its matching preserves both bits, so the old sets intersect in the same number $u$ on all three axes. Their intersection is a subsquare. A proper subsquare has at most half the order of its host, as seen by using one outside row in the old columns. Neither of our two subsquares can contain the other since both orders exceed $n/3$ and are below $n/2$. Put
\[
      p=p_{fg}=n-a-b-4u=-\langle v_f,v_g\rangle.
\]
The inner product is the same on every axis. Within $g$ the restriction of $f$ has defect $(a+p)/2$. On a line old in $g$ and new in $f$ this counts $f$-exceptions inside $g$, so it is between $0$ and $a$. Interchange $f$ and $g$ to obtain
\begin{equation}\label{pair1}
                   |p|\le\min(a,b).
\end{equation}
There are $v=m_g-u=(n+a-b+p)/4$ such lines on each axis. On each line put $e=(a+p)/2$. Of the $a$ exceptions, $e$ lie inside $g$ and $a-e$ have just one old label for $g$. When counted across the three axes, cells of the former type appear three times, and those of the latter type once. Consequently
\begin{align}
 |E_f\cap E_g|&=a(n+a)/2-v\big(e+3(a-e)\big),\notag\\
 4|E_f\cap E_g|&=2ab+(n-a-b)p+p^2 .\label{pair2}
\end{align}
If $n>2ab+a+b+1$ then $p\ge0$. For otherwise $q=-p$ is an integer between $1$ and $\min(a,b)$ and $q(n-a-b-q)\ge n-a-b-1>2ab$, contradicting \eqref{pair2}. The first inequality follows by subtracting its right side and factoring out $q-1$.

In the range $n>3s$ the same formula gives the lower bound
\begin{equation}\label{negative}
                 p\ge-\frac{2ab}{n-3s}.
\end{equation}
Indeed if $p=-q<0$ then $q(n-a-b-q)\le2ab$. In particular $p=-a$ would force $n\le 2a+3b$. Hence if $n>5s$ all restrictions to a different member have positive defect, even when $p<0$.

The two numerical restrictions are already present in \cite[Theorem 2]{BVW}. In the notation $m=m_f\le l=m_g$ the first one there is $0\le m-2u\le n-2l$. Here $m-2u=(b+p)/2$ and $b\le a$, giving exactly \eqref{pair1}. For the second, the difference of the two sides simplifies to
\[
             ab-u^2+(n-2m-2l+3u)^2
                =ab+2up+p^2=2|E_f\cap E_g|.
\]
Our use of the exceptional cells will also keep track of the binary word on each triple.
\section{How many members have the same restriction?}
Let $n>7s$ and fix a host $h\in\mathcal F$ of defect $c$. Intersect each other member with $h$, merging identical subsquares. Denote the new family by $\mathcal F'$ and its parameters, measured inside $h$, by primes. The host has order $n'=(n-c)/2$. The word of $f|_h$ is the restriction of the word of $f$ to the old labels of $h$.

\begin{lemma}\label{lift}
Each image has at most two preimages. If distinct $f,g$ give the same image, then $f+g=h$ in binary words and the defects of $f,g,h$ and their common restriction all coincide. In particular,
\begin{equation}\label{rec}
           D=2D'+\sum_{f\ {\rm single}}p_{fh},
\end{equation}
where the sum includes just the members other than $h$ whose image has a single preimage.
\end{lemma}
\begin{proof}
Fix an image of order $u$ and form a graph on the labels outside $h$. Join two labels of different axes if the third label of their cell belongs to the image. Each vertex has exactly $u$ neighbours on each other axis. Indeed the third label is old for $h$ and one of the remaining two is new, forcing the other to be new as well. For a preimage $f$ the endpoints of each edge have the same bit. Write $a=a_f$ and $p=p_{fh}$. On each axis the numbers of old and new exterior labels for $f$ are
\[
                m_f-u=u+(c+p)/2,\qquad u+(a+c)/2.
\]
Both numbers lie between $u$ and $u+s$. Since $u\ge(n-3s)/4>s$, any two exterior labels of the same bit on the same axis have a common neighbour on another axis. The edges also join these sets across axes. Thus there are exactly two connected components.

A distinct preimage must exchange the bits of the two components. The words agree inside $h$, giving $f+g=h$. Multiplication of their sign vectors yields $p_{fg}=c$, $p_{fh}=a_g$ and $p_{gh}=a_f$. By \eqref{pair1} the three defects coincide. The restriction defect is the same by the formula $(a+p)/2$. For a single preimage twice the image defect equals its contribution plus $p$. These facts and $n=c+2n'$ give \eqref{rec}.
\end{proof}

When all pair parameters are nonnegative this implies $D'\le D/2$. Our first descent will also use \eqref{rec} with negative parameters.
\section{Components and character counts}
Assume $n>7s$. In this section consider \emph{all} actual subsquares of each allowed defect, whether selected or not. Join two of the same defect $a$ when their parameter $p$ equals $a$. A component will always refer to this graph on all subsquares, including isolated vertices.

\begin{lemma}\label{linear}
Each component is a clique and becomes a binary vector space upon adjoining the zero word.
\end{lemma}
\begin{proof}
For distinct $f,g$ of defect $a$, adjacency is equivalent to $f+g$ being a subsquare of the same defect. In one direction this follows from the character sum for $f+g$. Conversely if $p=a$, then $e=a$ in the count leading to \eqref{pair2}. Hence each $f$-exception is either all old or all new for $g$, and conversely. On the symmetric difference of the two exceptional sets the sum word is all ones. On other cells its three bits have even sum. Thus it has no cell with exactly one new label. Its sign sum is $-a$ on each axis, as required.

Suppose distinct $f,g,h$ of defect $a$ satisfy $f\sim g$ and $g\sim h$. If $f$ and $h$ are nonadjacent, $l=g+h$ is an actual member different from $f$. In $f$ the restrictions of $h,l$ have inner product
\[
       \sum_{f=0}v_h v_l=\sum_{f=0}v_g=(-a-p_{fg})/2=-a
\]
on any axis. They are distinct. Both defects are positive and at most $a$ by \eqref{pair1} and the observation after \eqref{negative}, and the first is $(a+p_{fh})/2<a$. This contradicts \eqref{pair1} inside $f$, whose order is greater than $3s$. Thus adjacency is transitive on distinct members. The sum of adjacent words lies in their component since adding one of the words again gives the other.
\end{proof}

Let $U$ be such a space of size $k$, with defect $a$ on its nonzero members. Each label on an axis determines its evaluation functional $\alpha\in U^*$. We call this its signature. The number of labels of each signature is
\begin{equation}\label{mult}
        m=\frac{n+a}{k}\quad(\alpha\ne0),\qquad m-a\quad(\alpha=0).
\end{equation}
Indeed the indicator of a signature $\alpha$ at a label $i$ is
$k^{-1}\sum_{f\in U}(-1)^{f(i)+\alpha(f)}$, by cancellation under translation whenever the two linear forms differ. Summing over $i$ proves the formula. In particular $m\ge a$ and $a(k-1)\le n$.

In a cell each signature belongs to the span of the other two, since a functional separating it from that span would see just one new label. When two signatures are different, the third is their sum, including the case of one zero. Two identical signatures $x$ only allow $0$ and $x$. For $m=a$ this recovers exactly the binary block square of Section 1, with $V=U^*$. The Latin property on every smaller block follows by its size and the Latin property of $L$.

\begin{lemma}\label{outside}
For a subsquare $h$ outside the component, of defect $b\le s$, the numbers $p_{hf}$ for $0\ne f\in U$ have a common value $p$ and $k\mid b-p$. If $k>s+2s^2/(n-3s)$, then $p=b<a$. When all the pair parameters are nonnegative, $k>s$ suffices.
\end{lemma}
\begin{proof}
Restriction to the old labels of $h$ is linear on $U$ with trivial kernel, since a nonzero kernel word would be a subsquare containing $h$. Its nonzero images are genuine subsquares of positive defect at most $s$. Whenever three such images sum to zero, each defect is the pair parameter of the other two, so all three coincide by \eqref{pair1} inside $h$. Thus all nonzero images have the same defect, also when there is only one. Their defects are $(a+p_{hf})/2$, proving constancy.

For any nonzero signature $\alpha$, multiply the indicator in the proof of \eqref{mult} by $v_h(i)$ before summing. The resulting character sum over the block is $(p-b)/k$, an integer. By \eqref{negative} we have $0\le b-p\le s+2s^2/(n-3s)$, with upper bound $s$ for nonnegative $p$. In the stated ranges divisibility forces $p=b$. Since $p\le a$, equality $a=b$ would put $h$ in the component.
\end{proof}
\section{Choosing a host when the weighted bound fails}
\label{choose}
Suppose that $S_0>n_0\ge16s^2$. We may take $s$ to be the actual initial maximum defect. Use a subscript $i$ after $i$ restrictions, writing $s_i$ for the current maximum. We descend until $n_i<11s$, comparing to the original $s$ throughout. The next section proves that there are always enough members for the following step.

Suppress the subscript in $M,n,S$ and put $u_i=2s_i^2/(n-3s_i)$. At a step with $n\ge11s$, $M>12s$ and $S>n$, write
\[
                  P_h=\sum_{f\ne h}p_{fh}.
\]
The squared norm of $\sum_f v_f$ on one axis is $Mn-\sum_h P_h$. Projection onto the constants gives
\[
               \sum_h P_h\le Mn-S^2/n<(M-1)n.
\]
Call a component large at this step if its space has size $k>s_i+u_i$. There is at most one, since each forces all outside defects to be smaller than its own by Lemma~\ref{outside}. If such a component exists, exclude its selected members from the choice of host. There remains at least one choice, by $a(k-1)\le n<S$ for its defect $a$.

Each excluded member has $P_h=S-a$, because each partner contributes its own defect. If $J$ members were excluded, their total contribution is greater than or equal to $Jn-Ja$, where $Ja\le n$. Thus among the remaining choices the average of $P_h$ is below $n$, and the average defect is at most $S/M$. Choose a remaining $h$ with defect $c$ such that
\[
                          Mc+P_h\le S+n.
\]
Restrict the entire family, including members omitted from the host choice. Write $L$ for the sum in \eqref{rec} over single preimages. Doubled members contribute $c$ each to $P_h$ by Lemma~\ref{lift}. In particular
\begin{align}
 L&\le P_h,\qquad Mc+L\le S+n,\qquad L\le Mc,\label{step}\\
 2S'&=S-c+L,\qquad 2n'=n-c,\qquad 2s'\le s_i+c,\label{size}\\
 M-M'&\le (s_i+u_i)/2.\label{members}
\end{align}
Indeed doubled images come only from the component of $h$, which has at most $s_i+u_i-1$ nonzero elements including $h$. The loss is one for $h$ and one for each pair. There remains a nonempty family, all of whose defects are positive and at most $s_i$.

We claim $S'>n'$. Otherwise $0<S-n\le-L$. By \eqref{negative},
\[
           L\ge -2cS/(n-3s)\ge -S/4.
\]
Hence $S\le4n/3$ and $Mc\le S+n-L\le 5S/4+n\le8n/3$. Since $L<0$, some member of defect $a$ has $p_{fh}=-v$ with $v\ge1$. Applying \eqref{pair2} to this pair gives
\[
                   11s\le n\le a+c+v+2ac/v\le3s+2sc.
\]
It follows that $c\ge4$ and $M\le(8/3)(2+3/4)s=22s/3$, a contradiction.
\section{Bounds along the sequence of restrictions}
Consider any prefix of $i$ steps for which the construction has been legitimate. Its final order is at least $5s$, since each step starts at order at least $11s$ and $c_j\le s$. We control $M_i$ without estimating the number of steps in advance. From \eqref{step} and \eqref{size},
\[
                 (M_j+1)c_j+2S_{j+1}\le2S_j+n_j .
\]
Summing this, and then summing $2M_{j+1}s_{j+1}\le M_j(s_j+c_j)$, gives
\[
     \sum_{j<i}M_j c_j\le4M_0s,\qquad
     \sum_{j<i}M_j s_j\le6M_0s-2M_i s_i.
\]
Here $n_j\le2^{-j}n_0$ and $n_0<S_0\le M_0s$. In the reverse direction $n_{i-l}\ge2^l n_i$, so
\[
      \sum_{j<i}u_j\le\sum_{l\ge1}\frac{2s^2}{2^l n_i-3s}
               \le\frac{2s^2}{n_i-3s/2}\le4s/7.
\]
Apply \eqref{members} in the form $M_j^2-M_{j+1}^2\le M_j(s_j+u_j)$. Since $M_0>16s$, summation yields
\[
 M_i^2\ge M_0^2-\frac{46}{7}M_0s+2M_i s_i
            >\frac{33}{56}M_0^2+2M_i s_i .
\]
As $\sqrt{33/56}>49/64$, this first gives $M_i>(49/64)M_0>s_i$. Completing the square then gives
\begin{equation}\label{largeM}
            M_i>(49/64)M_0+s_i>(49/4)s+s_i .
\end{equation}
This verifies $M>12s$ inductively. The orders strictly decrease, so we reach $5s\le n_i<11s$ with a strict counterexample.

We also need to bound the maximum defect there. Put $\alpha_i=s_i/s$. Summing $2s_{j+1}\le s_j+c_j$ and using monotonicity of $s_j$ gives
\[
   (i+1)s_i-s\le\sum_{j<i}c_j\le256s/49,
       \qquad \alpha_i\le305/(49(i+1)).
\]
For a second estimate let $U_j=S_j+n_j$. By \eqref{step} and \eqref{size}, $L_j\le U_j/2$ and $2U_{j+1}=U_j+L_j-2c_j$. Thus $U_{j+1}\le3U_j/4$ and $M_j c_j\le2U_j-2U_{j+1}$. For $i\ge1$ we get
\[
 \sum_{j<i}2^jM_jc_j\le2U_0+\sum_{j=1}^{i-1}2^j U_j
                   \le(4(3/2)^i-2)M_0s.
\]
Using $M_j>3M_0/4$ and $2^i s_i\le s+\sum_{j<i}2^j c_j$ gives $\alpha_i\le(16/3)(3/4)^i$. Together,
\begin{equation}\label{scale}
                          2^i\alpha_i^6\le32.
\end{equation}
Indeed $\alpha_i\le1$ suffices through $i=5$. At $i=6$ use $305/343<0.89$ and $64(0.89)^6<32$. At $i=7$ the geometric bound is below $3/4$, and the ratio for the sixth-power estimate is $2(3/4)^6<1$ thereafter.
\section{A bound from the three axes together}
\begin{proof}[Conclusion of the proof of Theorem~\ref{bound}]
Write $N=n_i=rs$ for the final order, $5\le r<11$, and set $\alpha=s_i/s$, $M=M_i$. Iterating \eqref{size} gives $16s^2\le n_0\le 2^i(N+s)$. Thus \eqref{scale} gives
\begin{equation}\label{alpha}
                          s\alpha^6\le2(r+1).
\end{equation}
Take uniform probability on each axis. For $f$ of defect $a$ write $t=a/N$, and centre and normalize its sign function on each axis:
\[
                    w_f=(v_f+t)/\sqrt{1-t^2}.
\]
On the product of the three axes let $z_f$ be the product of the three functions $w_f$ on their respective coordinates. Put $\mathcal L=N\mathbf1_{\{\rm cells\}}$. Then $\|\mathcal L\|^2=N$ and $\|z_f\|=1$. Integration against $\mathcal L$ is uniform averaging on cells, where any two coordinates are independent. On cells the average product of the three signs is $1-t-t^2$ by the count of $E_f$. Replacing each $v_f$ by $v_f+t$ gives $1-t-t^2+t^3$ by pairwise independence. Consequently
\[
          \langle \mathcal L,z_f\rangle
           =\sqrt{\frac{1-t}{1+t}}\ \ge\sqrt{\frac{r-\alpha}{r+\alpha}} .
\]

For $f\ne g$ of defects $a,b$ the single-axis correlation is the same on all three axes. Apply \eqref{negative} with $s_i$ to obtain
\begin{align*}
 \rho_{fg}
 &=\frac{-p_{fg}/N-ab/N^2}{\sqrt{(1-a^2/N^2)(1-b^2/N^2)}}\\
 &\le\frac{\alpha^2(r+3\alpha)}{(r^2-\alpha^2)(r-3\alpha)}
 \le \alpha^2 F(r),\qquad F(r)=\frac{r+3}{(r^2-1)(r-3)} .
\end{align*}
Only an upper bound is needed, since $\langle z_f,z_g\rangle=\rho_{fg}^3$. Cauchy--Schwarz with $\mathcal L$ and $\sum z_f$ gives
\[
 M^2\frac{r-\alpha}{r+\alpha}\le N(M+M^2\alpha^6 F(r)^3).
\]
Use \eqref{largeM} and \eqref{alpha} to deduce
\[
          \frac{r-\alpha}{r+\alpha}-\frac r{49/4+\alpha}
                             \le2r(r+1)F(r)^3 .
\]
The left side decreases in $\alpha$ for $0\le\alpha\le1$ and $r\le11$. Setting $\alpha=1$ yields
\[
 g(r)=\frac{r-1}{r+1}-\frac{4r}{53}\le
 h(r)=2\frac r{r-1}\frac{1}{(r-1)^2(r+1)^2}
                      \left(1+\frac6{r-3}\right)^3 .
\]
But $g$ is concave, and $h$ is convex as a product of positive decreasing convex functions. At the endpoints we have
\[
    g(5)=46/159>5/18=h(5),\qquad
    g(11)=1/318>264(14/960)^3=h(11).
\]
Concavity of $g-h$ gives the contradiction throughout the interval.
\end{proof}
\section{What complete restrictions imply}
We turn to Theorem~\ref{rigid}. In this and the next two sections we use the local assumptions
\begin{equation}\label{local}
                    n\ge33s^2,\qquad D\le M ,
\end{equation}
taking $s$ to be the actual maximum defect. All $p$ are nonnegative by \eqref{pair2}, and $M\ge n/(s+1)$. Each host has order $n'\ge16s^2$. By Theorem~\ref{bound} and Lemma~\ref{lift},
\[
         0\le D'\le D/2,\qquad M'\ge M-(J_h+1)/2 ,
\]
where $J_h$ is the number of selected members of the component of $h$. The members in other components all have single images in the sense of Lemma~\ref{lift}.

If all members are in one component of defect $a$, take $k,m$ as in \eqref{mult}. Then
\[
                      D=k(m-a)+a(k-1-M).
\]
Since $k\ge M+1$ we must have $m=a$, giving completion. In particular this handles $s=1$, because the defect of a restriction is a positive integer $(1+p)/2\le1$, so $p=1$ for every pair.

Call a host good when its family of restrictions is completable in its own square. For a good host $h$ all the restrictions have one defect $b_h$. We show that if all hosts are good, all members are in one component.

Assume all are good. Then $2b_h=a_f+p_{fh}$ for any $f\ne h$, and $2b_h+a_h$ has a common value, say $T$. For any three different members $f,g,h$, if two merge in the third then all their defects coincide. Otherwise, on each axis set $C=-\sum v_fv_gv_h$. In $h$ the two restrictions lie in the same kernel family and have pair parameter $b_h$. Hence
\[
       2b_h=p_{fg}+C,\qquad C=a_f+a_g-a_h,
\]
using $p_{fg}=T-a_f-a_g$. Permuting the three members shows that the three defects coincide again. Thus there is one defect $a$ and a common pair parameter $p$. We need only rule out $p<a$.

There are now no mergers, $C=a$ for all distinct triples, and each restriction has defect $b=(a+p)/2<a$. The full spaces completing the restrictions have the same order $k$, with
\[
       n=a+(a+p)(k-1),\qquad M\le k,\qquad
       D=a(k-M)+p(k-1).
\]
For $p\ge1$, $D\le M$ forces $M=k$ and $p=1$, since $k$ is large by \eqref{local}. If $p=0$, $a$ is even and $M\ge ak/(a+1)$. The latter inequality is strict since $a+1$ is odd, greater than one and cannot divide $k$. In either case $M>2k/3$.
\section{Extension on a dense subset of a binary space}
Fix $h$ and identify the completed space of restrictions in $h$ with $U$ of size $k$. Index the original words by $f_x$, where $x$ runs through a subset $S_*$ of $U$ of size $M$ and $f_0=h$. Here $x$ is the restricted word, and $0$ is the zero word on the old labels of $h$. We have
\begin{equation}\label{partial}
             f_x+f_y+f_{x+y}=h\qquad(x,y,x+y\in S_*).
\end{equation}
For indices zero or repeated this is immediate. In the other cases the sum on the left vanishes on the old labels of $h$ and its sign sum on each axis is $-a$ by the triple identity. As $h$ has $(n-a)/2$ old labels, its remaining labels must all have bit one in this sum.

\begin{lemma}\label{extension}
Let $S_*$ contain zero and have more than two thirds of the elements of a finite binary vector space $U$. A map $W$ into a binary vector space satisfying $W_x+W_y=W_{x+y}$ whenever all three indices belong to $S_*$ has a unique linear extension to $U$.
\end{lemma}
\begin{proof}
For a fixed $t\ne0$ consider the pairs $\{x,x+t\}$. Let $d$ of them be full, meaning that both points belong to $S_*$, and $e$ empty. Then
\[
               d=M-k/2+e,\qquad 2e\le k-M,\qquad d>2e,
\]
where $k=|U|$ and $M=|S_*|$. View the full pairs as vertices in the quotient by $\langle t\rangle$. Join two when their sum in the quotient meets $S_*$. Each vertex misses at most $e$ others, so the graph is connected. Otherwise a smallest component would have a vertex missing at least $d/2$ others.

For joined pairs choose representatives $x,y$ with $x+y\in S_*$. The given relation for $x,y$ and $x+t,y+t$ implies
\[
                       W_x+W_{x+t}=W_y+W_{y+t}.
\]
The common value defines the extension at $t$. It is forced by linearity and agrees with the original when $t\in S_*$, using the pair containing zero. For any two increments $t,u$ there are $x,x+t,x+t+u\in S_*$, since $3(k-M)<k$. Adding the corresponding values on two pairs gives the value on the third. This also holds for zero increments as $W_0=0$.
\end{proof}

Apply the lemma to $W_x=f_x+h$, using \eqref{partial}. We do not assume that the missing words give subsquares. For $t\ne0$, a full pair gives the identity $\sum(-1)^{W_t}=-p$ on each axis. The triple identity with $h$ gives $\sum(-1)^{h+W_t}=-a$. If the pair contains zero the latter follows directly from the sign sum of $f_t$. It also holds at $t=0$.

Thus every label defines an affine bit function of $t$, given by its position in $h+W_t$. By the same indicator expansion as in \eqref{mult}, the zero linear part occurs $(n-(k-1)p)/k=a$ times on each axis, while each other linear part occurs $(n+p)/k=a+p$ times. Inverting the signed count $-a$ at every $t$ also gives the difference of multiplicities with constant bit zero and one. For the zero linear part the difference is $-a$, so all $a$ labels are constant one. Call them special. For every other linear part the difference is zero, so there are $b=(a+p)/2$ copies of each of its two affine functions. Call these labels ordinary.

Take an ordinary row and a special symbol. In their cell the zero sets of the row and column functions cannot meet $S_*$ simultaneously, or there would be a single new label. If the column is ordinary the two affine hyperplanes cannot coincide because $M>k/2$. They are either complements or intersect in an affine subspace of codimension two. The complement of $S_*$ contains at most one such subspace, since any two distinct ones have union of size at least $3k/8$. Only three affine hyperplanes contain a given subspace of codimension two. Hence all but at most $3b$ ordinary rows can use only complementary ordinary columns for the special symbols. There are at most $b$ such columns per row.

At least $a-b$ special symbols in each remaining ordinary row must therefore occur in special columns. Each of the $a$ special columns uses the $a$ special symbols only once apiece. This forces
\[
                (2k-5)b(a-b)=(n-a-3b)(a-b)\le a^2 .
\]
But $p$ is zero or one, $a\ge2$ and $b(a-b)=(a^2-p^2)/4\ge3a^2/16$. This is impossible for $k\ge8$, as holds under \eqref{local}. We have proved that if all hosts are good, the family is completable.
\section{Descent with a small deficit}
Still under \eqref{local}, suppose the family is not completable. Then $s\ge2$, $M\ge44$, and there is at least one bad host. Consider a component with $J>M/2$ selected members, if one exists. Its size after adjoining zero satisfies $k\ge J+1>s$. By Lemma~\ref{outside} every outside member has defect strictly smaller than the component defect $a$.

If just one selected member $h$ lies outside, put $c=a_h$. All $J$ members give single images in $h$ and contribute $c$ each in \eqref{rec}, so $D\ge Jc$ and $c=1$. We have $m=(n+a)/k\ge a+1$. Indeed $m=a$ would give an actual kernel family of total weight $n$ to which one could add $h$, contradicting Theorem~\ref{bound}. Now
\[
     (a+1)M\le(a+1)k\le mk=n+a=aM+1+D\le(a+1)M+1.
\]
Thus $k=M$, $m=a+1$ and $D=M-1$. Since $a>1$ has the parity of $n$, it is odd. This is the exceptional case, whose detailed structure we give in Section~\ref{central}.

If at least two selected members lie outside the majority component, every outside member $h$ is bad. Indeed the restriction of a majority member has defect $(a+a_h)/2$, whereas the restriction of another outside member $g$ has defect at most $(a_g+a_h)/2$, strictly smaller. Choose a host of minimum defect. It is outside, $J_h\le M/2$ and $c=a_h\le n/(M-1)$.

If there is no majority and at most one good host, choose a bad one of minimum defect among bad hosts. Again $J_h\le M/2$ and $c\le n/(M-1)$ since $S\le n$. In the remaining case there are at least two good hosts and no majority. For any given $f$ choose a good $g\ne f$. For every member $l\ne g$,
\[
                      b_g\le a_l\le2b_g
\]
by $2b_g=a_l+p_{lg}$ and $0\le p_{lg}\le a_l$. It follows that $(M-1)b_g\le S\le n$, so in particular $s\le 2n/(M-1)$. Choose any bad host.

Except in the exceptional case we have thus chosen a bad host and obtained
\begin{equation}\label{next}
 M'\ge3M/4-1/2,\quad M'-1\ge(8/11)(M-1),\quad 0\le D'\le D/2.
\end{equation}
Also either $c\le n/(M-1)$ or $s\le2n/(M-1)$. The family in the host is not completable by badness. Its relative deficit satisfies $D'/M'\le (11/16)D/M$. Hence it cannot be exceptional at a later step where \eqref{local} holds, since then $M'\ge44$ whenever the new maximum defect is at least two. If that defect is one, the family is already completable.

\begin{proof}[Proof of the dichotomy in Theorem~\ref{rigid}]
Suppose the initial family is neither completable nor exceptional and $n_0\ge720s_0^2$. Then $s_0\ge2$. The bound $n_0\le M_0(s_0+1)$ gives $M_0\ge 720s_0^2/(s_0+1)\ge960$. As long as \eqref{local} holds, \eqref{next} gives
\[
   \frac{n_i}{M_i-1}\le\left(\frac{11}{16}\right)^i\frac{n_0}{M_0-1}
        \le\frac{31}{20}s_0\,2^{-i/2}.
\]
Here we use $11/16<1/\sqrt2$. Set $A_i=(9/2)s_0\,2^{-i/2}$. We verify $s_i\le A_i$ at each step. If $c_i\le n_i/(M_i-1)$, use $2s_{i+1}\le s_i+c_i$. Otherwise use $s_{i+1}\le s_i\le2n_i/(M_i-1)$. The required numerical inequality is
\[
          \max\{(9/2+31/20)/2,31/10\}<9/(2\sqrt2).
\]
Also $n_{j+1}=(n_j-c_j)/2$ and $c_j\le A_j$, whence
\[
  n_i\ge 2^{-i} n_0-\sum_{j<i}2^{j-i}A_j
      \ge\frac{720}{(9/2)^2} A_i^2-(1+\sqrt2)A_i
      \ge 33s_i^2 .
\]
The last estimate uses $A_i\ge s_i\ge1$, since \eqref{next} leaves a nonempty family. This verifies \eqref{local} at the next step, so the process must continue indefinitely. The orders are strictly decreasing positive integers, a contradiction.
\end{proof}
\section{The exceptional family and its centre}
\label{central}
In the exceptional case the selected component has all $k-1$ nonzero words, defect $a$, with $m=a+1$ in \eqref{mult}. Thus each axis has one central label of zero signature. The other blocks are indexed by the nonzero vectors of a binary space of order $k$, each with $m$ labels. Here are the precise rules for the underlying square.

For distinct nonzero indices $x,y$ the block rectangle is a Latin square of order $m$ on the symbols indexed by $x+y$. For each nonzero $x$ take the rows, columns and symbols of block $x$ together with the three central labels. These sets form a Latin square of order $m+1$, with the central cell using the central symbol. Both rules follow from the signature condition after \eqref{mult}, since the allowed symbol set has exactly the required size. Conversely any such choice with the same central cell gives a Latin square. In a row of nonzero index $x$ the off-diagonal rectangles use every nonzero symbol block except $x$ exactly once as a block, and the remaining small square supplies that block and the central symbol. The central row uses all symbols by the small squares, and the column argument is identical. Each nonzero linear functional selects a subsquare of order $1+(k/2-1)m$, hence defect $a$.

For the extra member $h$ of defect one, $p_{hf}=1$ for every component member. The character calculation in Lemma~\ref{outside} gives sign sum zero on each nonzero block. The centre on each axis is new since the total sum is $-1$. Thus $m=2r$, with exactly $r$ old labels in each nonzero block of each axis. On every off-diagonal rectangle the sum of the three bits for $h$ must be even, since its old sets give a half-order subsquare and hence no exceptional cells there. In each small square of order $2r+1$ the old sets must give a subsquare of order $r$. Conversely these rules suffice for the old sets of $h$ to give a subsquare of order $r(k-1)=(n-1)/2$. The two distinct defects exclude completion.

For existence, fix the old halves and on each off-diagonal rectangle use addition in $\mathbb Z_2\times\mathbb Z_r$, using the first coordinate for the bit. In each small square take disjoint label sets $1,\dots,r$ for old labels and $\mathbb Z_{r+1}$ for new labels, with centre 0. Use any old Latin square on the old rows and columns. A mixed pair consisting of old $i$ and new $y$ gives new $i+y$ modulo $r+1$. For new row $y$ and new column $z$ use new $y$ if $y=z$ and old $y-z$ modulo $r+1$ otherwise. Each old line uses all labels. On a new row $y$ the mixed cells miss exactly the new symbol $y$, which the diagonal supplies, and the remaining cells use all the old symbols. The column check is the same. This realizes the exceptional family for each odd $a\ge3$ and arbitrarily large powers of two $k$.
\section{Sharp deficits}
\begin{proof}[Proof of Corollary~\ref{gap}]
The zero deficit case follows from Theorem~\ref{rigid}, since a proper subfamily of a full kernel family has smaller total weight. If a noncompletable family is not exceptional, then $D\ge M+1$. This gives
\[
                 n\le sM+D\le (s+1)D-s .
\]
In the exceptional case $D=(n-1)/(a+1)$. If $a<s$ then $(s-a)D\ge s+1$ by the order hypothesis, so $D\ge(n+s)/(s+1)$ still holds. The remaining case has $a=s$ odd and at least three. A family of one defect cannot be exceptional, and for such a family we may replace $s$ by that defect.

For sharpness in the one-defect problem take $a=s\ge2$ and the construction with a central label, with $m=a+1$ and $k$ any sufficiently large power of two. The construction of the square itself works for even $a$ too, without the requirement for the extra member. One may take any small Latin squares with the stated central cell. Select just the $k-1$ kernel members. Then
\[
        n=k(a+1)-a,\qquad M=k-1,\qquad D=k=(n+a)/(a+1).
\]
Completion would require space size $(n+a)/a=k(a+1)/a$, strictly between $k$ and $2k$. This gives sharpness for the general even bound also. For the general odd bound with $s\ge3$, use the additional member in Section~\ref{central} with $a=s$.

It remains to exhibit noncompletion for $s=1$. Use $m=2$ with a centre, and $k=2^d$, $d\ge3$. Index the labels in each nonzero block by bits. On an off-diagonal rectangle of indices $x,y$ put output bit $l=i+j+e_{xy}$ for the input bits $i,j$, with addition modulo two. Choose three independent vectors $x_0,y_0,t$. Set $e_{x_0y_0}=1$ and all other entries zero. Use any three-element Latin squares for the central blocks with the common central cell.

We again have $k-1$ kernel members. Completion would require another defect-one subsquare $h$. Every defect-one pair has $p=1$ by the restriction formula. Inversion of the character sums on our given space gives one old and one new label for $h$ on each nonzero block. This inversion uses only the common pair value, even if the given space is part of a larger component. Thus on the nonzero blocks the bits of $h$ have the form $i+u_x,j+v_y,l+w_{x+y}$. The old row and old column in each off-diagonal rectangle must give an old symbol, forcing
\[
                        e_{xy}=u_x+v_y+w_{x+y}.
\]
Sum over $\{x_0,x_0+t\}\times\{y_0,y_0+t\}$. By independence all four rectangles are off the diagonal and use nonzero blocks. On the right every term occurs twice, whereas the left side sums to one. This contradiction gives noncompletion with $D=k=(n+1)/2$.
\end{proof}
\section{A small obstruction and reproducible checks}
It is important that the implication from good hosts to completion was proved under a size hypothesis. The following square has order eight. Read its rows, columns and symbols in the order $A,\ldots,H$.
\[
 \begin{array}{cccccccc}
 A&G&B&H&F&E&C&D\\
 C&B&H&F&G&D&E&A\\
 H&A&C&E&D&G&F&B\\
 G&F&E&D&C&B&A&H\\
 F&H&D&C&E&A&B&G\\
 E&D&G&B&A&F&H&C\\
 D&C&F&A&B&H&G&E\\
 B&E&A&G&H&C&D&F
 \end{array}
\]
Use the triples of labels $AEF,BDF,CDE$, making the same choice on each axis. They give three subsquares of order three with $p=0$ for every pair, and $D=2$. Each host is idempotent on its three labels, so its three diagonal cells form the full kernel family on the three nonzero binary vectors in dimension two. The two restrictions at that host are among these cells. Nevertheless completion of the original family would require space size $8/2+1=5$. A separate direct check tries all $\binom83^2=3136$ pairs of three-element row and column sets and finds only the three indicated subsquares.

Separately, we checked the central constructions in 29 labelled squares. For eight choices of order across six of these squares, we enumerated 35,566 row sets in total, recovering subsquares without their block labels. For fixed $m$ rows, join a column to a symbol when one of these rows places that symbol there. The resulting bipartite graph is $m$-regular. Components have at least $m$ vertices on each side. A subsquare on these rows must occupy exactly one component with $m$ vertices on each side, and every such component gives a subsquare. In each of the two order-fifteen examples we checked 6,435 row sets. The untwisted construction had fifteen subsquares of order seven, and the single change in the proof of Corollary~\ref{gap} left seven.

For the extension argument we tested 74,375 pairs in spaces of sizes four, eight and sixteen. Each pair consists of a dense set containing zero and an independently chosen nonzero increment. The increment need not belong to the set. Smaller density can disconnect the graph used in Lemma~\ref{extension}. In three-bit notation take $\{0,1,2,4,7\}$ with increment 3. The full pairs $\{1,2\}$ and $\{4,7\}$ have no link since all cross sums are 5 or 6. These tests check examples and individual steps only. The order thresholds in the proofs are independent of the checks.
\section*{Context and scope}
The two-subsquare constraints in \cite[Theorems 2 and 6]{BVW} are a starting point. Bounds for individual orders appear in \cite{BSW,BCW}. In the proof of Theorem 9 in \cite{BCW}, equation (4) combines weighted counts of two orders through a chosen cell in a comparison involving dihedral group tables. Here the weights concern a whole family of large subsquares, and the ambient square stays fixed when testing completion. Binary structure also occurs in \cite[Theorem 3]{Wall} for subquasigroups, where the coordinate labels are related. We make no priority claim for binary structure itself. At exactly half the order, Kim \cite[Remark 4.3(ii)]{Kim} relates the existence of a subsquare to a nonzero binary homomorphism on a coordinatizing loop. Theorem 4.4 there records the rank bound of Moorhouse. That case has defect zero and is excluded here.
\section*{Coverage and review}
The numerical thresholds, restricted exception and distinction between single and mixed defects are part of the statements. Sharpness along sequences does not give an exact maximum at every order. The Lean checks cover three local statements used in the extension argument. The Lean source, programs and run records are private and are not distributed with this paper. The proofs of the weighted inequality, its structural consequences and the constructions are given in the text. They have not been formally verified.

\section*{Human and AI contributions}
Xiao Yichen set the research direction and objectives, organized the work, allocated computing resources, made interim research decisions, selected the result and managed dissemination.

OpenAI Codex contributed to the mathematical exploration and proof derivations, Lean formalization, implementation, computational checks, literature searches and preparation of the manuscript.

\end{document}